\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage[textwidth=154mm,top=23mm,bottom=23mm,headheight=15pt]{geometry}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{xcolor}

\definecolor{navy}{HTML}{174A82}
\definecolor{pine}{HTML}{006051}
\definecolor{wine}{HTML}{78283A}

\usepackage[colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=wine,
  pdftitle={When Do Standard and Maximal Quantum Divergences Agree?},
  pdfauthor={Samuil Petkov}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\dd}{\mathrm{d}}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries When Do Standard and Maximal\\Quantum Divergences Agree?\par}
\vspace{7pt}
{\large Samuil Petkov\par}
\vspace{2pt}
{\small \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France\par}
{\small\href{mailto:samuil.petkov@ens.psl.eu}{\texttt{samuil.petkov@ens.psl.eu}}\par}
\vspace{3pt}
{\small 30 December 2026\par}
\end{center}
\newcommand{\one}{\mathbf{1}}
\newcommand{\nn}[2]{\left\lVert #1\right\rVert_{#2}}
\newcommand{\K}{K_\lambda}
\newcommand{\Kh}{\widehat K_\lambda}
\newcommand{\gap}{G_\lambda}
\begin{abstract}
The standard and maximal quantum divergences agree on commuting
states. We characterize equality for a continuous operator convex
function on $[0,\infty)$. In finite
dimension, if both values are finite and the states do not commute, equality
holds exactly for polynomials of degree at most two. The proof expresses
the difference for a single rational function as a sum of squares. This
removes the restriction on the number of points in the support of the representing measure in the
strict comparison theorem of Hiai and Mosonyi.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 81P45. Secondary 15A60.}

\section{The equality question}
For probability distributions $p$ and $q$ with $q_i>0$, a classical
$f$-divergence averages a function of the likelihood ratio against $q$
\cite{PetzIntro}. The result is $\sum_i q_i f(p_i/q_i)$. A quantum state
is a positive semidefinite matrix of trace one. If two states commute,
their common eigenbasis gives two lists of probabilities to which we can
apply this formula. For states with no common eigenbasis, there are several
ways to extend the comparison. Two of them will concern us here.

Let $\rho$ and $\sigma$ be positive semidefinite matrices on a finite-dimensional
complex space. We allow arbitrary traces. The support of a matrix is the
orthogonal complement of its kernel. Suppose first that
$\operatorname{supp}\rho\subseteq\operatorname{supp}\sigma$. We restrict
both matrices to the support of $\sigma$, where it is invertible.
Choose orthonormal eigenbases with $\rho u_i=p_i u_i$ and $\sigma v_j=q_j v_j$.

\paragraph{The standard divergence.}
Each eigenvector of $\sigma$ can contribute to several eigenvectors of
$\rho$, with weights given by squared overlaps. This gives the standard
divergence of Petz \cite{Petz,HM},
\[
 S_f(\rho\Vert\sigma)=\sum_{i,j}q_j f(p_i/q_j)
                               |\langle u_i,v_j\rangle|^2 .
\]
For states, $p_i|\langle u_i,v_j\rangle|^2$ and
$q_j|\langle u_i,v_j\rangle|^2$ form two classical probability distributions
on pairs $(i,j)$. These are the Nussbaum--Szko{\l}a distributions
\cite{NS,AJ}. Their classical divergence is precisely the sum above.
We omit pairs with zero overlap and keep the terms with $p_i=0$
whenever the overlap is nonzero.

\paragraph{The maximal divergence.}
Alternatively, one can form a matrix analogue of the likelihood ratio first.
Set $A=\sigma^{-1/2}\rho\sigma^{-1/2}$ and apply $f$ to its eigenvalues.
The maximal divergence of Matsumoto \cite{Mat} is
\[
 \widehat S_f(\rho\Vert\sigma)=\Tr\bigl[\sigma f(A)\bigr].
\]
Equivalently, it is the trace of the matrix
$\sigma^{1/2}f(A)\sigma^{1/2}$, called the perspective of $f$ \cite{EH}.
When the matrices commute the two calculations agree. What does equality
tell us in the other direction?

\newpage
\subsection*{One pair of states}
Consider
\[
 \rho=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 \sigma=\begin{pmatrix}1/2&1/4\\1/4&1/2\end{pmatrix}.
\]
They do not commute. For $f(x)=(x-1)^2$, both divergences equal
$\Tr(\rho^2\sigma^{-1})-1=5/3$. Now divide the quadratic by
$(x+1)/2$. The new function is $f_{1/2}(x)=2(x-1)^2/(x+1)$.
The eigenvalues of $\sigma$ are $3/4$ and $1/4$, and each squared overlap
is $1/2$. Consequently
\[
 S_{f_{1/2}}=1+\frac{1}{28}+\frac{9}{20}=\frac{52}{35},\qquad
 \widehat S_{f_{1/2}}=\frac{20}{11}.
\]
To see the second value directly, write $M=(\rho+\sigma)/2$.
Section~\ref{s:gap} gives $\widehat S_{f_{1/2}}=\Tr[M^{-1}(\rho-\sigma)^2]$.
Here $(\rho-\sigma)^2=5\one/16$, $\Tr M=1$ and $\det M=11/64$.
The change of denominator has exposed a difference that the quadratic missed.

\subsection*{The function class and the result}
A function is operator convex if the convexity inequality holds for
Hermitian matrices of all sizes with spectra in its domain. The order is
$A\le B$ when $B-A$ is positive semidefinite \cite{Jensen}.
For $0<\lambda<1$ put
\[
 f_\lambda(x)=\frac{(x-1)^2}{(1-\lambda)x+\lambda}.
\]
We use the following representation for $x\ge 0$.
\begin{equation}\label{e:rep}
 f(x)=c_0+c_1x+c_2(x-1)^2+
         \int_{(0,1)}f_\lambda(x)\,\dd\nu(\lambda).
\end{equation}
The coefficients are real, the measure $\nu$ is positive and the integral
is finite at every $x\ge0$. This includes every continuous operator convex
function on $[0,\infty)$ by the classical integral representation
\cite[Eq.~(2.2)]{HM}. For a related representation at zero see
\cite[Theorem~8.1]{HMPB}.

For clarity, write $\eta$ for the measure denoted by $\lambda$ in
\cite[Eq.~(2.2)]{HM}. In its integral the denominator is $x+t$.
Set $\lambda=t/(1+t)$ and take $\nu$ to be the image of
$(1+t)^{-1}\dd\eta(t)$ under this change of variable. Continuity at zero
gives $\int t^{-1}\dd\eta(t)<\infty$ \cite[p.~8]{HM}. Thus there is no atom
at $t=0$, and the integral in \eqref{e:rep} at $x=0$ equals this same
finite quantity.

\begin{theorem}\label{t:eq}
Assume \eqref{e:rep} and $\operatorname{supp}\rho\subseteq
\operatorname{supp}\sigma$. Then $S_f\le\widehat S_f$. Equality holds
if and only if $\rho$ and $\sigma$ commute or $f$ is a polynomial of
degree at most two on $[0,\infty)$.
\end{theorem}

Hiai and Mosonyi \cite[Theorem~4.3]{HM} proved strict comparison for
noncommuting pairs under a lower bound on the number of points supporting
the representing measure. They asked whether this bound was needed and
removed it for qubits \cite[Proposition~4.7]{HM}. See also Bluhm and Capel
\cite[Remark~3.25]{BC}. The order relation extends to von Neumann algebras
\cite[Theorem~6.4]{VM}. Here we show why one interior kernel suffices for
strictness in every finite dimension.
\newpage
\section{An exact gap for one kernel}\label{s:gap}

The rational function $f_\lambda$ will be our basic kernel. Its denominator
has a different meaning in each divergence. The standard formula divides
by a weighted average of two eigenvalues. In the maximal formula we invert
a weighted average of the two matrices. To compare these operations we
express both answers in the same pair of bases.

We allow arbitrary supports and work on the support of $\rho+\sigma$. Fix $0<\lambda<1$ and put
\[
 a=1-\lambda,\quad M=a\rho+\lambda\sigma,\quad D=\rho-\sigma,\quad
 W=M^{-1},\quad L=WD,\quad H=L-L^* .
\]
In this section $B_{ij}$ means $\langle u_i,Bv_j\rangle$ for any matrix $B$. In particular $(L^*)_{ij}$ is an entry of the adjoint taken in these two bases.

For $f_\lambda$ write the standard and maximal divergences as $\K,\Kh$. Using the convention of \cite{Salazar} for the standard kernel, we get
\[
 \K=\sum_{i,j}\frac{|D_{ij}|^2}{ap_i+\lambda q_j},
 \qquad \Kh=\Tr(DWD).
\]
A term with zero denominator contributes zero. The first formula follows from $D_{ij}=(p_i-q_j)\langle u_i,v_j\rangle$ \cite{NS,AJ}. For $\sigma>0$ the second follows by factoring $M$ through $\sigma^{1/2}$. The formulas extend to singular matrices by adding $\epsilon\one$ to both matrices and taking $\epsilon\downarrow0$, as in \cite[Definition~3.21 and Proposition~3.22]{HM}. In this limit $M$ stays invertible on the chosen space and entries with $p_i=q_j=0$ vanish throughout.

\begin{lemma}\label{l:gap}
With the same convention at zero,
\begin{equation}\label{e:gap}
 \boxed{\displaystyle \gap:=\Kh-\K
 =a\lambda\sum_{i,j}\frac{p_iq_j}{ap_i+\lambda q_j}\,|H_{ij}|^2.}
\end{equation}
\end{lemma}

\begin{proof}
We have $ML=L^*M=D$ and $DL=L^*D=DWD$. Since $\rho=M+\lambda D$ and $\sigma=M-aD$, we have $\rho L=L^*\rho$ and $\sigma L=L^*\sigma$. Hence $D=a\rho L+\lambda L^*\sigma$. In the mixed bases,
\[
 D_{ij}=ap_iL_{ij}+\lambda q_j(L^*)_{ij},\quad
 \Kh=\Tr(L^*ML)=\sum_{i,j}\left(ap_i|L_{ij}|^2+\lambda q_j|(L^*)_{ij}|^2\right).
\]
The subtraction now involves only scalars. For $r,t\ge0$ with $r+t>0$,
\[
 r|z|^2+t|w|^2-\frac{|rz+tw|^2}{r+t}
   =\frac{rt}{r+t}|z-w|^2.
\]
Use $r=ap_i$, $t=\lambda q_j$, $z=L_{ij}$ and $w=(L^*)_{ij}$.
The term with $r=t=0$ vanishes. Summing gives \eqref{e:gap}.
\end{proof}

\subsection*{When does the variance vanish?}
When both states are invertible, all the weights in \eqref{e:gap} are
positive and a zero gap forces $H=0$ at once. If a state is singular, some
entries are invisible in the sum. The following trace argument recovers
them.

If $\gap=0$, then every entry with $p_iq_j>0$ has $H_{ij}=0$. Equivalently $\rho H\sigma=0$. Since $H^*=-H$, we also have $\sigma H\rho=0$. Subtract to obtain
\[
 0=\rho H\sigma-\sigma H\rho=DHM-MHD,
 \qquad WDH=HDW .
\]
But $H=WD-DW$, and cyclicity of the trace gives
\[
 \Tr(H^*H)=-\Tr(H^2)=-\Tr(WDH-HDW)=0 .
\]
Thus $H=0$. As $MHM=DM-MD=\rho\sigma-\sigma\rho$, the two matrices commute. The converse follows directly from \eqref{e:gap}. 

\newpage
\section{Integrating the comparison}

\begin{proof}[Proof of Theorem~\ref{t:eq}]
Return to the support of $\sigma$. For $1,x,x^2$ the two formulas give
the same answers, respectively $\Tr\sigma$, $\Tr\rho$ and
$\Tr(\rho^2\sigma^{-1})$. For the last identity in the maximal formula,
move the two outer factors $\sigma^{-1/2}$ around the trace.
This proves equality for every polynomial of degree at most two.

Substitute \eqref{e:rep} in the two finite spectral sums. Each kernel
is integrable at every argument that occurs, so subtraction gives
\[
  \widehat S_f-S_f=\int_{(0,1)}\gap\,\dd\nu(\lambda).
\]
Section~2 gives nonnegativity. If the matrices do not commute, every
integrand is strictly positive. If $f$ is not quadratic or affine,
$\nu$ cannot be the zero measure. Thus the integral is strictly positive.
\end{proof}

\subsection*{Allowing arbitrary supports}
Work on the support of $\rho+\sigma$. For $\epsilon>0$ add
$\epsilon\one$ to each matrix. Assume the corresponding standard and
maximal divergences converge to finite values $S_f,\widehat S_f$ along
a common positive sequence $\epsilon_n\to0$. For operator convex $f$ these are the finite values in \cite[Eqs.~(3.9) and (3.29)]{HM}.

For a continuous operator convex function on $[0,\infty)$ these values
are both finite precisely when the support inclusion holds or
$\lim_{x\to\infty} f(x)/x$ is finite
\cite[Corollary~3.4 and Proposition~3.29]{HM}. Thus, for example,
the kernel $f_{1/2}$ admits arbitrary supports, whereas the quadratic
$(x-1)^2$ needs the inclusion.

\begin{theorem}\label{t:finite}
For any $f$ satisfying \eqref{e:rep} with the stated finite limits, the same comparison and equality criterion hold,
without any inclusion of supports.
\end{theorem}
\begin{proof}
A common shift preserves commutation. For commuting pairs or polynomials
of degree at most two the values agree at every step. Otherwise
$\nu\ne0$. Let $G_{\lambda,n}$ denote the regularized kernel gap.
Strictness at each $n$ alone would say little about the limit. What
matters is that for every fixed $0<\lambda<1$,
$G_{\lambda,n}\to\gap>0$. Indeed the standard formula adds $\epsilon_n$
to each denominator and leaves the numerator unchanged. The maximal
formula uses $(M+\epsilon_n\one)^{-1}$, which tends to $M^{-1}$ on the
chosen space. Fatou's lemma now gives
\[
 \widehat S_f-S_f
 =\lim_n\int G_{\lambda,n}\,\dd\nu(\lambda)
 \ge\int\gap\,\dd\nu(\lambda)>0 .
\]
Finiteness is needed to subtract the limits.
\end{proof}

\paragraph{Why compare the kernels directly?}
For density matrices with $\sigma>0$ and operator convex $f$, another proof of the order
relation prepares the states from a classical pair attaining the maximal divergence \cite{Lanier} and
applies monotonicity \cite{HP}. The equality question then concerns a
channel and the states it preserves \cite{HME}. In the direct argument,
one weighted variance already detects commutation, even when the measure
in \eqref{e:rep} consists of a single atom.

\newpage
\normalsize
\appendix
\section{The statement checked in Lean}

On the support of $\sigma$, the Lean proof computes the maximal
divergence in a basis in which $\sigma$ becomes the identity by
congruence. Choose an invertible $B$ and numbers $r_k\ge0$ such that
\[
  \sigma=BB^*,\qquad \rho=B\,\diag(r_k)\,B^* .
\]
For example, diagonalize $\sigma^{-1/2}\rho\sigma^{-1/2}$ with
a unitary matrix $U$ and take $B=\sigma^{1/2}U$.
Conversely, for any such factorization $\sigma^{-1/2}B$ is unitary.
Thus the maximal divergence is
\[
  \widehat S_f=\Tr(B\,\diag(f(r_k))\,B^*)
              =\sum_k (B^*B)_{kk} f(r_k).
\]
This change of basis does not require the two original matrices to
commute. The columns of $B$ need not be orthogonal.

\paragraph{The scalar input.}
The formal statement takes a real function on the half line in the form
\[
 f(x)=c_0+c_1x+c_2(x-1)^2+
       \int_{(0,1)}\frac{(x-1)^2}{(1-b)x+b}\,\dd\mu(b).
\]
The measure is positive, and the integral is finite for every $x\ge0$.
The coefficient $c_2$ may have either sign.

\paragraph{The two spectral sums.}
Both lists of weights have mass $\Tr\sigma$ and first moment $\Tr\rho$.
They also have the same second moment, $\Tr(\rho^2\sigma^{-1})$.
In the formal proof the quadratic calculation uses the endpoint $b=1$.
For a noncommuting pair Section~2 gives a positive gap for every
$0<b<1$. Its integral is positive as soon as $\mu$ is nonzero.

\paragraph{Scope of the check.}
The theorem \texttt{standard\_maximal} in \texttt{HMTheorem.lean}
uses the two definitions in Section~1 on the support of $\sigma$.
It assumes $\ker\sigma\subseteq\ker\rho$ and identifies the
second spectral sum with the trace formula on that support.
For a single kernel, \texttt{joint\_support\_iff} in
\texttt{HMRestriction.lean} proves the equality criterion on the support
of $\rho+\sigma$ without any inclusion assumption.

\paragraph{Arbitrary supports.}
The theorem \texttt{arbitrary\_finite} in \texttt{HMRegular.lean}
uses the support of $\rho+\sigma$. It assumes that the two regularized
divergences have finite limits along a common sequence $\epsilon_n\to0^+$
and proves the equality criterion for those limits. To see why no continuous
choice of eigenvectors is needed, observe that the equation
\[
 a\rho X+\lambda X\sigma+\epsilon X=\rho-\sigma
\]
has a unique solution for $\epsilon>0$. In the two spectral bases each entry
of $X$ is $D_{ij}/(ap_i+\lambda q_j+\epsilon)$. Evaluating
$\Tr(XD^*)$ before and after the shift shows that the standard kernel
can only decrease under regularization. The maximal kernel converges by
continuity of the inverse on the joint support. Thus a positive gap for a
fixed kernel stays bounded away from zero, as required for Fatou's lemma.

The file \texttt{HMFrom22.lean} also derives both results from the
positive-argument formula of Hiai and Mosonyi \cite[Eq.~(2.2)]{HM},
its weighted integrability condition and continuity at zero. Lean verifies
the change of measure and the passage to the endpoint. We use the
classical representation theorem as cited in Section~1. Throughout
Theorem~\ref{t:finite} both limits are finite.

\paragraph{Lean proofs and examples.} \href{https://github.com/SamPetkov/quantum-divergence-equality}{\texttt{github.com/SamPetkov/quantum-divergence-equality}}.

\paragraph{AI assistance.}
AI systems assisted with the mathematical arguments, the search for prior
work, the Lean proofs and the preparation of this manuscript.
\end{document}